\pdfoutput=1

\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}
\hypersetup{
  pdftitle={Planted Kernels and Polynomial Threshold Tests for Binary Matrix Nonsingularity},
  pdfauthor={Zachary A. Hampton and Bilal Khan},
  pdfsubject={Distributional cancellation and exact threshold votes},
  pdfkeywords={binary matrices, nonsingularity, polynomial threshold functions, cylinder intersections, Lean 4}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F_2}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\PTF}{\mathrm{PTF}}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\GIP}{\mathrm{GIP}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\mc}{\operatorname{mc}}
\newcommand{\sr}{\operatorname{signrank}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\mathrm d}
\newcommand{\proj}{\Pi_{\mathcal K}}
\newcommand{\bavg}{\mathcal D}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi}\,\nolinkurl{#1}}}
\newcommand{\id}[1]{\texttt{\detokenize{#1}}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\propref}[1]{Proposition~\ref{#1}}
\newcommand{\corref}[1]{Corollary~\ref{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{document}
\preprinttitle{Planted Kernels and Polynomial Threshold Tests\\
for Binary Matrix Nonsingularity}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
Choose a uniform nonzero vector $v$ in $\mathbb{F}_2^n$ and condition a uniform
binary $n\times n$ matrix $X$ on $Xv=0$. For any fixed real quadratic phase
$e^{iQ(X)}$, the change in expectation, taken in absolute value before
averaging over $v$, is at most $4n\,2^{-n/4}$. For any real quadratic
threshold the bound is $O(n^5\log n\,2^{-n/4})$. The proof imposes the
constraints one row at a time and controls a convolution of two random
kernel densities.

For every fixed $d$, a direct-sum argument gives exponentially small gaps
for products of functions of modulus at most one, each omitting a row
block in a prescribed partition into $d+1$ blocks. This also bounds the uniform covariance of
binary nonsingularity with real degree-$d$ thresholds. Separately, a
generalized inner product restriction gives an exponential lower bound on
the total integer weight of exact votes of these thresholds.

Lean~4 checks the signed quadratic phase and threshold bounds, the
Cauchy--Binet identities and binary slice ranks, the generalized inner
product determinant, vote and spectral bounds, and results on sign-rank,
margin complexity and $\gamma_2$. The library has 377 theorem
declarations, no admitted proofs and only standard axioms. The
higher-degree distributional result is proved in prose. AI tools assisted extensively with this work.
\end{abstract}

\section{A hidden linear constraint}\label{sec:intro}

Let $U$ be uniform on $\F^{n\times n}$ and let $P_v$ be its conditional law
given $Xv=0$, for $v\ne0$. Under $P_v$ the rows are independent and uniform
in the hyperplane $v^\perp$. Write $P=\E_{v\ne0}P_v$ for the mixture with a
uniform direction. The bit
\[
 F_n(X)=\det_{\F}(X)=\ind[\ker X=\{0\}]
\]
has expectation $p_n=\prod_{j=1}^n(1-2^{-j})>1/4$ under $U$ and zero under
$P$. Indeed, expose the rows in order and bound the product from $j=2$
onwards by $1-\sum_{j=2}^n2^{-j}$. Can a threshold of a quadratic polynomial
in the entries detect this change?

For a test $H$ with complex values define
\[
 \Delta_v(H)=\E_{P_v}H-\E_U H,\qquad
 \Delta(H)=\E_{v\ne0}\Delta_v(H),\qquad
 \bavg_\beta(H)=\E_{v\ne0}\beta_v\Delta_v(H).
\]
We call the last expression the signed gap and allow complex signs
$|\beta_v|\le1$. Its supremum in modulus equals $\E_{v\ne0}|\Delta_v(H)|$
by aligning the arguments of the summands. The test is fixed across all
directions. If it could depend on $v$, even the test $[Xv=0]$ would have
gap $1-2^{-n}$.

\subsection{The main bound}

We evaluate real polynomials on the entries as numbers in $\{0,1\}$.
A $\PTF_d$ is the bit $\ind[Q(X)\ge0]$ for a real polynomial of degree at
most $d$, including its constant term. A phase has the form $e^{iQ(X)}$,
with any frequency absorbed into the coefficients. Put
\begin{equation}\label{eq:mass}
 \eps_n=4n\,2^{-n/4},\qquad R_s=(s+1)(s+1)!,\qquad
 B_s=2+\ln(2R_s+1).
\end{equation}
Here $s$ counts Boolean features used as inputs to a real affine threshold.

\begin{theorem}[Signed planted-kernel cancellation]\label{thm:main}
Let $n\ge2$ and $|\beta_v|\le1$. For every real polynomial $Q$ of degree at most two,
\begin{equation}\label{eq:main}
 |\bavg_\beta(e^{iQ})|\le\eps_n,\qquad
 |\bavg_\beta(\ind[Q\ge0])|\le B_{n^4}\eps_n .
\end{equation}
If $H$ is one of these tests and $b_H$ its respective bound, then
\[
 |\Delta(H)|\le\E_{v\ne0}|\Delta_v(H)|\le b_H,\qquad
 S_2(H):=\E_{v\ne0}|\Delta_v(H)|^2\le 2b_H.
\]
In particular the threshold bound is $O(n^5\log n\,2^{-n/4})$, uniformly
in the coefficients and with ties accepted.
\end{theorem}

The second moment follows from $|\Delta_v|\le2$ and the signed bound.
For a bit one can replace $2b_H$ by $b_H$. Sections~\ref{sec:quadratic}
and~\ref{sec:transfer} prove the theorem. The exponent is in $n$, the
square root of the input length.

\subsection{Two further questions}

\textbf{Correlation with the answer.}
The mixture $P$ gives greater weight to matrices with larger kernels.
It differs from the uniform law on singular matrices. Also, $U$ itself
assigns mass to both answers. To bound uniform covariance with $F_n$ we
will separately analyze $U_*=U(\,\cdot\mid F_n=1)$. For every bounded $H$,
\begin{equation}\label{eq:cov}
 \E_U[(F_n-p_n)H]=p_n(\E_{U_*}H-\E_U H).
\end{equation}
At fixed $d$, \thmref{thm:cyl} gives $2^{-\Omega_d(n)}$ bounds on this
difference and on the planted gap for products of functions omitting
row blocks. These bounds extend to all degree-$d$ phases and thresholds.
Centering matters because even the constant zero predictor has uniform
accuracy $1-p_n$.

\textbf{Exact computation.}
An integer-weight vote of $\PTF_d$ gates computing $F_n$ must separate
scores on $U_*$ and $P$. Independently, \secref{sec:gip} restricts the
determinant to generalized inner product on $d+1$ strings of length
$\lfloor(n-1)/d\rfloor$. This gives a total absolute top weight lower
bound of $2^{\Omega_d(n)}$ at fixed $d$, and
$2^{\Omega_c(n^{1-2c}/\log n)}$ at $d=\lfloor c\log_2 n\rfloor$ for
fixed $0<c<1/2$.

\subsection{Relation to previous work}

\citet{SS} study rank and determinant when two parties hold additive
shares $A,B$ of a matrix. Here the input is a single matrix. For any
block of rows the density of planting depends on the kernel of those
rows. In the quadratic proof a new row supplies a Walsh coefficient
that controls the convolution of two independent copies of this density.

The higher-degree proof uses multiparty Cauchy--Schwarz
\citep{BNS,VW}. The resulting kernels share many rows. We show that
their sum is direct with high probability for an unequal row partition.
On the generalized inner product restriction, the classical coordinatewise
calculation suffices. \citet{KKLMO} also study generalized inner product
against De Morgan formulas with low-communication leaves, including
polynomial thresholds.

We use integer representations \citep{Muroga}, the discriminator argument
\citep{HMPST}, Forster's bound \citep{Forster} and sign matrix factorizations
\citep{LMSS}. Table~\ref{tab:map} identifies the formally verified results.

\clearpage
\section{What the planted law measures}\label{sec:trace}

Write $V=\F^n$, $q=2^n$, $N=q-1$ and $\nu(X)=\dim\ker X$. Unless indicated
otherwise, expectations over matrices or vectors are uniform, and separate
random inputs are independent. The likelihood ratio and its Walsh expansion
are
\begin{equation}\label{eq:likelihood}
 \rho(X)=\frac{\dd P}{\dd U}(X)=\frac qN(2^{\nu(X)}-1),\qquad
 \rho(X)-1=\frac1N\sum_{u,v\ne0}(-1)^{u^\top Xv}.
\end{equation}
Indeed, $q\ind[Xv=0]=\sum_{u\in V}(-1)^{u^\top Xv}$. Each nonzero
rank-one mask $uv^\top$ occurs once since $\F$ has only one nonzero
scalar. Thus $\E_U(\rho-1)^2=1$ by orthogonality. Since $\rho$ vanishes on
nonsingular matrices and strictly exceeds one elsewhere, $\TV(P,U)=p_n$.
The two Boolean tests attaining the absolute gap $p_n$ are $F_n$ and
$1-F_n$.

For an entrywise binary inner product $\langle D,X\rangle$ write
$\widehat H(D)=\E_U H(X)(-1)^{\langle D,X\rangle}$. We have
\begin{equation}\label{eq:walsh}
 \Delta_v(H)=\sum_{u\ne0}\widehat H(uv^\top),\qquad
 \Delta(H)=\frac1N\sum_{u,v\ne0}\widehat H(uv^\top).
\end{equation}
The sums for distinct $v$ have disjoint Fourier supports. In particular
$\psi_v=(q\ind[Xv=0]-1)/\sqrt N$ form an orthonormal system.
For its span $\mathcal K$ in $L^2(U)$ this gives
$S_2(H)=\|\proj H\|_2^2$. This projection records one sum per direction,
whereas the whole rank-one spectrum has $N^2$ coordinates.

\subsection{A trace and its diagonal energy}

Split $X$ into $a=\lfloor n/2\rfloor$ rows $L$ and $b=n-a$ rows $R$.
Assume $n\ge2$. Write $A=2^a-1$, $B=2^b-1$ and define
\[
 f_v(L)=\frac{2^a\ind[Lv=0]-1}{\sqrt A},\qquad
 g_v(R)=\frac{2^b\ind[Rv=0]-1}{\sqrt B},\qquad
 M_H(v,w)=\E_U H f_v g_w .
\]
Both families are centered and orthonormal, by the same Walsh calculation.
The next estimates distinguish the trace from a sum of squared entries.
Put $p_{k,n}=\prod_{j=0}^{k-1}(1-2^{j-n})$ for $0\le k\le n$.

\begin{proposition}[Matched trace and energy]\label{prop:trace}
If $|H|\le1$, then $\|M_H\|_F\le1$ and
\begin{align}
 \left|\Delta(H)-\frac{\sqrt{AB}}N\tr M_H\right|
 &\le \min\left\{\sqrt{\frac{A+B}N},
              \frac{2(p_{a,n}A+p_{b,n}B)}N\right\},\label{eq:trace}\\
 \left|\sqrt{S_2(H)}-\sqrt{\frac{AB}N}\,
              \|\diag M_H\|_2\right|
 &\le\sqrt{A/N}+\sqrt{B/N}.\label{eq:diag}
\end{align}
Consequently $\big|S_2(H)-\sum_v|M_H(v,v)|^2\big|\le 7\,2^{-n/4}$.
If the table $H(L,R)$ has complex rank at most $r$, then
$|\tr M_H|\le\sqrt r$.
\end{proposition}

\begin{proof}
Bessel's inequality for the products $f_vg_w$ gives the Frobenius
bound. Multiplication on the left and right by the two basis matrices,
with the uniform normalizations, cannot increase rank. The trace in
modulus is bounded by the sum of the singular values, at most
$\sqrt r\,\|M_H\|_F$.

Expanding the two row densities gives, for each $v$,
\begin{equation}\label{eq:split}
 \Delta_v(H)=\sqrt{AB}\,M_H(v,v)+\sqrt A\,\E H f_v+\sqrt B\,\E H g_v .
\end{equation}
The last two families together are orthonormal. Averaging and applying
Cauchy--Schwarz and Bessel gives the first trace estimate. For the other
estimate, the likelihood ratio on any $k$ rows of rank $r'$ is
$2^k(2^{n-r'}-1)/N$. It is below one precisely at $r'=k$, with
deficit $(2^k-1)/N$. Hence the marginal total variation distance is
$p_{k,n}(2^k-1)/N$. Each of the two averaged marginal terms in
\eqref{eq:split} is at most twice its distance in modulus, since a
conditional average of $H$ has modulus at most one.

For \eqref{eq:diag} take Euclidean norms in \eqref{eq:split} after
division by $\sqrt N$, and apply Bessel separately to the last two
vectors. Both norms being compared are at most one. Squaring and using
$N-AB=A+B$ bounds the energy error by
\[
 2(\sqrt{A/N}+\sqrt{B/N})+(A+B)/N.
\]
Indeed $A/N\le 2^{-b}$ and $B/N\le 2^{-a}$. As
$2^{-a/2}\le2^{1/4}2^{-n/4}$ and $2^{-b/2}\le2^{-n/4}$,
the displayed bound is at most $7\,2^{-n/4}$.
\end{proof}

The marginal estimate in \eqref{eq:trace} is $O(2^{-n/2})$ after taking
the average. In \eqref{eq:diag} the individual marginal errors can
interact with the diagonal before averaging. We will control the signed
gap directly, without interchanging these operations.

\begin{example}[A quadratic of full split rank]\label{ex:full}
For even $n=2a$ the phase $(-1)^{\sum_{i,j} L_{ij}R_{ij}}$ is a Walsh
matrix of order $2^{an}$. Orthogonality gives it full rank. Summing first
in $R$ shows that all its normalized Walsh coefficients on the full
matrix have modulus $2^{-an}$. Thus \eqref{eq:walsh} bounds its planted
gap by $N2^{-an}$, even though the rank estimate gives no useful bound.
\end{example}

\section{One additional row constraint}\label{sec:quadratic}

The following factorization permits arbitrary interactions within $L$.
After removing that single factor, fixing $R$ leaves a product over the
rows of $L$.

\begin{theorem}[Row factorization]\label{thm:factored}
With the balanced split above, suppose
\begin{equation}\label{eq:factored}
 H(L,R)=F(L)\prod_{j=1}^a h_j(L_j,R),
 \qquad |F|,|h_j|\le1 .
\end{equation}
Then $|\bavg_\beta(H)|\le\eps_n$ for all $|\beta_v|\le1$.
\end{theorem}

For a real quadratic, collect the terms internal to $L$ in one polynomial.
Assign a mixed term to the unique row of $L$ it touches, and assign all
terms internal to $R$ to the first row factor. Exponentiation gives
\eqref{eq:factored}. Thus \thmref{thm:factored} implies the phase part of
\thmref{thm:main}. We prove it using the same incremental calculation as
the Lean development.

\subsection{Two independent kernel densities}

For $x,v\in V$ put $\chi_v(x)=(-1)^{x\cdot v}$ and $w_v(x)=1+\chi_v(x)$.
For $R$ of height $b$ define
\[
 D_R(v)=
 \begin{cases}
  2^b\ind[Rv=0],&v\ne0,\\
  0,&v=0.
 \end{cases}
\]
For $v\ne0$ we have $\E_R D_R(v)=1$. For nonzero $v,w$,
\begin{equation}\label{eq:gram}
 \E_x w_v(x)w_w(x)=1+\ind[v=w],\qquad
 \E_R D_R(v)D_R(w)=
 \begin{cases}1,&v\ne w,\\2^b,&v=w.\end{cases}
\end{equation}
The identity on a row follows by orthogonality and the other by taking
a product over the rows. For an independent copy $T$ of $R$, put
\[
 C_{R,T}(z)=\sum_{v\in V}D_R(v)D_T(z+v).
\]

\begin{lemma}[Convolution estimate]\label{lem:conv}
For any family of functions $u_{R,T}:V\to\C$ with $|u_{R,T}|\le1$,
\[
 \E_{R,T}\sum_{z\in V}C_{R,T}(z)|\widehat u_{R,T}(z)|
 \le q\sqrt{q+2^{2b}},
 \qquad \widehat u(z)=\E_x u(x)\chi_z(x).
\]
\end{lemma}
\begin{proof}
Fix $z$ and expand $C_{R,T}(z)^2$. Each term indexed by $v,w$ with
$v\ne w$ has expectation at most one by independence and
\eqref{eq:gram}, since $z+v\ne z+w$. Each of the $q$ diagonal terms
costs at most $2^{2b}$. Terms with a zero density argument vanish. Hence
$\E\sum_z C_{R,T}(z)^2\le q^2(q+2^{2b})$. Parseval gives
$\sum_z|\widehat u_{R,T}(z)|^2\le1$ for every pair $R,T$. Cauchy--Schwarz
in the joint sum and expectation proves the result, even when the
function depends on both matrices.
\end{proof}

\subsection{Adding the left rows}

\begin{proof}[Proof of \thmref{thm:factored}]
For a subset $S$ of the left rows let
\[
 G_S=\E_{L,R} H(L,R)
  \sum_{v\ne0}\beta_v
  \left(D_R(v)\prod_{j\in S}w_v(L_j)-1\right).
\]
At $S=[a]$ this equals $N\bavg_\beta(H)$. At $S=\varnothing$ the centered
densities are orthogonal by \eqref{eq:gram}. Cauchy--Schwarz gives
\begin{equation}\label{eq:start}
 |G_\varnothing|^2\le (2^b-1)\sum_{v\ne0}|\beta_v|^2\le q2^b .
\end{equation}
Consider $i\notin S$. Since $w_v-1=\chi_v$, the increment
$G_{S\cup\{i\}}-G_S$ equals $\E_L F(L)\E_R Z_R(L)$, where
\[
 Z_R(L)=\sum_{v\ne0}\beta_v D_R(v)\,
 \chi_v(L_i)\prod_{j\in S}w_v(L_j)\prod_{j=1}^a h_j(L_j,R).
\]
Cauchy--Schwarz in $L$ removes $F$ and duplicates $R$. In detail,
\begin{equation}\label{eq:duplicate}
 |G_{S\cup\{i\}}-G_S|^2
 \le \E_L|\E_R Z_R(L)|^2
 \le \E_{R,T}\left|\E_L Z_R(L)\overline{Z_T(L)}\right|.
\end{equation}
For fixed $R,T$ and a pair of directions $v,w$, the expectation over
$L$ factors by rows. The new row $i$ contributes
$\widehat u_{R,T}(v+w)$, where
$u_{R,T}(x)=h_i(x,R)\overline{h_i(x,T)}$. For $j\in S$, the modulus of
the corresponding factor is at most $\E_x w_v(x)w_w(x)$ because the
weights are nonnegative. All other rows contribute at most one in modulus.

Off the diagonal the product is therefore at most
$|\widehat u_{R,T}(v+w)|$. On the diagonal it is at most
$2^{|S|}\le2^a$. Summing the first bound over all pairs and allowing the
second as an extra diagonal contribution bounds the inner modulus in
\eqref{eq:duplicate} by
\[
 \sum_z C_{R,T}(z)|\widehat u_{R,T}(z)|
       +2^a\sum_{v\ne0}D_R(v)D_T(v).
\]
By \lemref{lem:conv} and independence,
\begin{equation}\label{eq:cost}
 |G_{S\cup\{i\}}-G_S|^2\le q\big(\sqrt{q+2^{2b}}+2^a\big).
\end{equation}
Here $2^a\le\sqrt q$ and $2^b\le2\sqrt q$. Each of \eqref{eq:start}
and \eqref{eq:cost} is at most $4q^{3/2}$. There are $a$ increments,
$a+1\le n$, and $N\ge q/2$. Telescoping now gives
$|\bavg_\beta(H)|\le 2nq^{3/4}/N\le4nq^{-1/4}$.
\end{proof}

\begin{example}[Choosing a direction from half the rows]\label{ex:choice}
Choose deterministically $w(R)\in\ker R\setminus\{0\}$, possible since
$b<n$. The test $H=[Lw(R)=0]$ has form \eqref{eq:factored}. Under $U$
its conditional mean is $2^{-a}$. Under $P$ the planted vector given
$R$ is uniform among the $|\ker R|-1$ choices. A distinct direction
from $w(R)$ imposes an independent parity on each left row. Thus the
conditional mean increases by $(1-2^{-a})/(|\ker R|-1)$. The marginal
density of $R$ cancels the denominator, giving the exact value
\[
 \Delta(H)=\frac{2^b(1-2^{-a})}{2^n-1}.
\]
This example concerns the full factored class. It need not be a
quadratic phase.
\end{example}

\section{From phases to arbitrary real thresholds}\label{sec:transfer}

The discontinuity of a threshold makes a direct approximation of its
original real score inconvenient. We first change the representation on
a finite set, preserving the bit exactly. This also handles features
which are repeated or satisfy algebraic relations.

\begin{lemma}[Integer realization]\label{lem:integer}
Every affine threshold on $s$ bits, with ties accepted, has the same
truth table as an integer affine score with coefficients, including the
constant, of absolute value at most $(s+1)!$ and absolute score at least
one everywhere.
\end{lemma}
\begin{proof}
Work on the full cube $\{0,1\}^s$. Add a positive number smaller than
every nonzero negative slack in magnitude to the constant, taking any
positive number if there are no negative scores. The score now strictly
separates the two outputs. Scale by the reciprocal of its smallest
absolute value. If $\sigma_x=1$ at accepted points and $-1$ elsewhere,
the inequalities
\[
  \sigma_x(1,x)\cdot w\ge1\qquad(x\in\{0,1\}^s)
\]
are feasible. Their normals span $\R^{s+1}$, as seen at zero and the
unit vectors. Choose a feasible point with a maximal number of tight
inequalities. If their normals fail to span, take a nonzero direction
orthogonal to them. Some other left side changes along this direction.
Choose the sign so one such side decreases and move to the first new
equality. Finiteness gives a positive step, contradicting maximality.

Select $s+1$ independent tight rows forming a matrix $A$. By Cramer's
rule, multiplying $w$ by $|\det A|$ gives integer coordinates, each
up to sign a determinant with entries in $\{0,\pm1\}$. The Leibniz
formula bounds each by $(s+1)!$, and the margin is preserved since
$|\det A|\ge1$.
\end{proof}

\begin{lemma}[Fourier transfer]\label{lem:transfer}
Let $u_1,\ldots,u_s$ be Boolean functions on a finite set, and let
$\mathcal L$ be a complex linear functional on functions there. Suppose
\[
 \left|\mathcal L\left(\exp\big(i(\alpha_0+\textstyle\sum_j
                    \alpha_j u_j)\big)\right)\right|\le\delta
 \qquad(\alpha_0,\ldots,\alpha_s\in\R).
\]
If $h$ is a real affine threshold of the $u_j$, then
$|\mathcal L(h)|\le B_s\delta$ and
$|\mathcal L(1-2h)|\le(1+2B_s)\delta$.
\end{lemma}

\begin{proof}
Apply \lemref{lem:integer} to the threshold as a function of independent
feature bits, then substitute the actual features. Its integer score $Z$
lies in $[-R_s,R_s]$. Put $M=2R_s+1$, $T=Z+R_s$ and $\zeta=e^{2\pi i/M}$.
Fourier inversion on $\Z/M\Z$ gives
\[
 h=\ind[T\ge R_s]=\sum_{j=0}^{M-1} c_j\zeta^{jT},
 \qquad c_j=\frac1M\sum_{r=R_s}^{M-1}\zeta^{-jr}.
\]
For $1\le j<M$ the geometric sum and the chord bound for sine give
\[
 |c_j|\le\frac{1}{M|\sin(\pi j/M)|}
       \le\frac{1}{2\min(j,M-j)}.
\]
Consequently $\sum_j|c_j|\le 1+\sum_{r=1}^{R_s}1/r\le B_s$.
Every summand uses an allowed phase. The constant phase also costs at
most $\delta$, which gives the sign version.
\end{proof}

\begin{proof}[Completion of \thmref{thm:main}]
Use the $n^4$ features $X_e X_f$ for ordered pairs of matrix cells,
with $e=f$ encoding linear terms. A constant plus a real linear
combination of these features represents every real quadratic on the
cube. Apply \lemref{lem:transfer} to $\mathcal L=\bavg_\beta$ using
\thmref{thm:factored}. Finally,
$B_s=O((s+1)\log(s+2))$ follows from $(s+1)!\le(s+1)^{s+1}$.
\end{proof}

\section{Cylinder tests on the entire matrix}\label{sec:cyl}

We now give a prose proof for higher degrees. In this section the inputs
remain the rows of the original random matrix. The last block of rows
will act as a uniform linear map on several subspaces at once.

For $d\ge1$ and $n\ge2^d+d$, set
\begin{equation}\label{eq:blocks}
 k=2^d,\qquad m=\left\lfloor\frac{n}{2^d+d}\right\rfloor,\qquad
 \ell=\frac{m}{k},\qquad r=n-(2^d+d)m .
\end{equation}
Take $d$ blocks $X_1,\ldots,X_d$ of heights
$m_j=(2^{d-j}+1)m+r\ind[j=1]$ and a final block $Y=X_{d+1}$ of
height $m$. These sum to $n$ since $\sum_{j=1}^d2^{d-j}=2^d-1$.
By a cylinder product we mean
\begin{equation}\label{eq:cyl}
 H(X)=\prod_{j=1}^{d+1} H_j(X_{-j}),\qquad |H_j|\le1 ,
\end{equation}
where $X_{-j}$ lists all blocks except $X_j$. The factors may be
complex and can have arbitrary dependence on the blocks they see.

\begin{theorem}[Distributional cylinder bounds, prose]\label{thm:cyl}
For the partition \eqref{eq:blocks} and any product \eqref{eq:cyl},
\begin{equation}\label{eq:star}
 |\E_{U_*}H-\E_U H|\le16\cdot 2^{-\ell}.
\end{equation}
If $\ell\ge1$, then for all $|\beta_v|\le1$,
\begin{equation}\label{eq:signedcyl}
 |\bavg_\beta(H)|\le 14\cdot 2^{-\ell+\sqrt\ell},\qquad
 |\E_{U_*}H-\E_P H|\le 30\cdot 2^{-\ell+\sqrt\ell}.
\end{equation}
\end{theorem}

For $d=2$ the block heights are $3m+r,2m,m$. Two copies of each of
the first two blocks give four kernels. Their dimensions are typically
$m$ each, but the kernels in each pair sharing a block are dependent.
We need a statement about the dimension of their sum.

\subsection{The cube of kernels}

Let $M=(X_1,\ldots,X_d)$ denote vertical stacking. Draw two independent
copies $X_j^0,X_j^1$ for each $1\le j\le d$, all $2d$ blocks independent.
For $\omega\in\{0,1\}^d$ let
\[
 M_\omega=(X_1^{\omega_1},\ldots,X_d^{\omega_d}),\qquad
 K_\omega=\ker M_\omega .
\]

\begin{lemma}[Repeated Cauchy--Schwarz]\label{lem:box}
For any complex function $D(M,Y)$ and any $H$ in \eqref{eq:cyl},
\[
 |\E_U H D|^k\le
 \E_{\{X_j^0,X_j^1\}}\left|
 \E_Y\prod_{\omega\in\{0,1\}^d}\mathcal C^{|\omega|}D(M_\omega,Y)
 \right|,
\]
where $\mathcal C$ is complex conjugation and $|\omega|$ counts ones.
\end{lemma}
\begin{proof}
At stage $j$ the first $j-1$ blocks have been duplicated. Each remaining
factor is the product of its copies with conjugation according to the
parity of the prefix. In particular the factor from $H_j$ still omits
$X_j$ and is bounded by one. Denote it by $G$ and all other factors by
$T$, including the current product of copies of $D$. With $Z$ denoting
all variables except $X_j$,
\[
 |\E_Z G(Z)\E_{X_j}T(Z,X_j)|^2
 \le\E_Z|\E_{X_j}T(Z,X_j)|^2
 =\E_{Z,X_j^0,X_j^1}T(Z,X_j^0)\overline{T(Z,X_j^1)}.
\]
This proves the stage invariant, starting with the original factors.
After $d$ squarings the only surviving test factor comes from $H_{d+1}$.
It omits $Y$, so taking the inner expectation in $Y$ gives the claim.
\end{proof}

\begin{lemma}[Direct sum of the corner kernels]\label{lem:direct}
Except with probability less than $(2^{d+1}-1)2^{-m}$, every
$K_\omega$ has dimension $m$ and the sum of all $K_\omega$ is direct.
For each fixed realization with these properties, the restrictions
$(Y|_{K_\omega})_\omega$ of a single independent uniform $Y$ are
mutually independent uniform linear maps into $\F^m$.
\end{lemma}

\begin{proof}
A fixed $M_\omega$ has $n-m$ independent uniform rows. Each nonzero
combination is zero with probability $2^{-n}$, so failure of full row
rank at any corner has probability less than $2^d 2^{-m}$. Call this
failure event $E_0$.

Fix a level $j\in[d]$ and a prefix $\pi\in\{0,1\}^{j-1}$. Define
\[
 W_{j,\pi}=\sum_{\tau\in\{0,1\}^{d-j}}K_{(\pi,1,\tau)},\qquad
 D_j=2^{d-j}m .
\]
This is an ordinary sum of subspaces. Consider the event
\[
 E_{j,\pi}=\{\dim W_{j,\pi}\le D_j\ \text{and}\
           W_{j,\pi}\cap\ker X_j^0\ne\{0\}\}.
\]
Expose every copied block except $X_j^0$. This determines $W_{j,\pi}$
because each term uses $X_j^1$. If the dimension exceeds $D_j$ the event
is empty. Otherwise the conditional probability is at most
$(2^{D_j}-1)2^{-m_j}<2^{-m}$ by a union bound over its nonzero vectors.
Here $m_j\ge D_j+m$. We have imposed no rank or intersection condition
involving the unexposed block.
There are $\sum_j2^{j-1}=2^d-1$ prefix events, which gives the claimed
failure bound together with $E_0$.

Outside this union, let $\sum_\omega v_\omega=0$ with
$v_\omega\in K_\omega$. We show that the sum over every prefix vanishes.
The empty prefix is the given relation. If the sum at $\pi$ vanishes,
write its child sums as $w_0,w_1$. Then $w_1=w_0\in\ker X_j^0$ and
$w_1\in W_{j,\pi}$. As $E_0$ did not occur, all the component dimensions are $m$,
so $\dim W_{j,\pi}\le D_j$. The absence of
$E_{j,\pi}$ forces both child sums to vanish. Induction to the leaves
gives $v_\omega=0$ at every corner.

Finally, concatenate bases of the $K_\omega$ and extend the resulting
independent list to a basis of $V$. A uniform linear map $Y$ sends this
basis to independent uniform vectors of $\F^m$, since the list of images
parametrizes all such maps bijectively. Disjoint portions of the list
specify the restrictions. This independence is conditional on the fixed
copied blocks.
\end{proof}

\subsection{Centering on the final block}

\begin{corollary}\label{cor:center}
If $|D|\le C$, $\E_Y D(M,Y)=0$ for every $M$, and for fixed $M$ the
dependence on $Y$ is through $Y|_{\ker M}$, then
\begin{equation}\label{eq:center}
 |\E_U H D|\le 2 C\,2^{-\ell}.
\end{equation}
\end{corollary}
\begin{proof}
On the good event of \lemref{lem:direct} the inner expectation in
\lemref{lem:box} is a product of zero means. Elsewhere its modulus is
at most $C^k$. Take the $k$th root and use $d+1\le 2^d=k$.
\end{proof}

\begin{proof}[Proof of \thmref{thm:cyl}]
Write $J(M)=\ind[\rank M=n-m]$. If $J=0$, completion to full rank
is impossible. Otherwise $Y$ must be injective on the $m$-dimensional
kernel, so $\E_Y F_n=p_mJ$. Thus $D=F_n-p_mJ$ meets the hypotheses
of \corref{cor:center} with $C=1$. Using $p_n=p_m\E J$ gives
\[
 |\E_U H(F_n-p_n)|\le2\cdot 2^{-\ell}+2p_m\Pr[J=0]
 \le2\cdot 2^{-\ell}+2\cdot 2^{-m}.
\]
Divide by $p_n>1/4$ and apply \eqref{eq:cov} to obtain \eqref{eq:star}.

For the signed law put
\[
 \rho_\beta(X)=\frac qN\sum_{v\in\ker X\setminus\{0\}}\beta_v,\qquad
 \bar\beta=\frac1N\sum_{v\ne0}\beta_v,\qquad
 W_\beta=\rho_\beta-\bar\beta .
\]
Then $\bavg_\beta(H)=\E_U H W_\beta$. The mean on the final block is
\[
 \E_Y W_\beta=\frac1N\sum_{v\ne0}\beta_v
             (2^{n-m}\ind[Mv=0]-1).
\]
The summands before weighting are orthogonal by \eqref{eq:gram} with
height $n-m$. Consequently
\begin{equation}\label{eq:marginal}
 \|\E_Y W_\beta\|_1\le \|\E_Y W_\beta\|_2
 \le \sqrt{(2^{n-m}-1)/N}\le 2^{-m/2}.
\end{equation}

We truncate using the nullity of the entire matrix. For $1\le j\le n$,
\begin{equation}\label{eq:tail}
 \Pr_U[\nu(X)\ge j]\le 4\cdot 2^{-j^2}.
\end{equation}
Indeed there are at most $2^{nj}/(2^{j^2}p_j)$ subspaces of dimension
$j$, by counting ordered bases. The probability of killing a given
one is $2^{-nj}$. Moreover $|\rho_\beta|\le\rho\le 2^{\nu(X)}$, since
$2^{\nu(X)}\le q$ in \eqref{eq:likelihood}.

For $\ell\ge1$ let $\tau=\lfloor\sqrt\ell\rfloor$,
$g=\rho_\beta\ind[\nu(X)\le\tau]$ and $D=g-\E_Y g$. The full kernel
is $\ker(Y|_{\ker M})$, so the dependence condition holds even if
$M$ has deficient rank. Since $|D|\le 2^{\tau+1}$, \corref{cor:center}
gives $|\E_U HD|\le4\cdot 2^{\tau-\ell}$. Centering the discarded part
costs at most twice its $L^1$ norm. By \eqref{eq:tail},
\[
 2\|\rho_\beta-g\|_1\le8\sum_{j=\tau+1}^{\infty}2^{j-j^2}
 \le\frac{128}{15}\,2^{-\tau(\tau+1)}
 <9\cdot 2^{-\tau(\tau+1)},
\]
because successive ratios are $2^{-2j}\le1/16$. Decomposing
$W_\beta=D+\E_Y W_\beta+(\rho_\beta-g)-\E_Y(\rho_\beta-g)$ yields
\[
 |\bavg_\beta(H)|\le
  4\cdot 2^{\tau-\ell}+2^{-m/2}+9\cdot 2^{-\tau(\tau+1)}
 \le 14\cdot 2^{-\ell+\sqrt\ell}.
\]
Here $\tau\le\sqrt\ell$, $\tau(\tau+1)\ge\ell-\sqrt\ell$ and
$m/2\ge\ell$. Taking $\beta_v=1$ and using \eqref{eq:star} proves the
last assertion.
\end{proof}

\subsection{Consequences for polynomial tests and exact scores}

\begin{corollary}[Thresholds on the full matrix]\label{cor:all}
Put $s=n^{2d}$ and assume $\ell\ge1$. Every $\PTF_d$ test $h$ satisfies
\begin{align*}
 \E_{v\ne0}|\Delta_v(h)|&\le14B_s\,2^{-\ell+\sqrt\ell},\\
 |\E_U[(F_n-p_n)h]|&\le16p_n B_s\,2^{-\ell},\\
 |\E_{U_*}h-\E_P h|&\le30B_s\,2^{-\ell+\sqrt\ell}.
\end{align*}
For degree-$d$ phases the three bounds hold with $B_s$ replaced by $1$.
\end{corollary}
\begin{proof}
Each monomial touches at most $d$ of the $d+1$ blocks. Assign it to the
first block it misses. Group terms by that choice and exponentiate the
sum to obtain \eqref{eq:cyl}. For thresholds use ordered $d$-tuples of
cells as features, repeating an entry to pad any nonconstant monomial
of lower degree. Apply \lemref{lem:transfer} to each functional, using
\eqref{eq:cov} for the second one. For the first, take the supremum over
$\beta$ after applying the lemma.
\end{proof}

For fixed $d$ we have $\ell=\Theta_d(n)$ and $\ln B_s=O_d(\log n)$.
In particular both full-rank conditioning and planting give exponential
decay. Under a fair choice between $U_*$ and $P$, a bit test predicts the
correct answer with advantage at most half its absolute expectation
gap. This experiment gives equal prior probability to the two answers.

\begin{corollary}[Exact integer top weight]\label{cor:vote}
If $F_n=\ind[\sum_j w_j h_j\ge\theta]$ everywhere, with integer $w_j$,
real $\theta$ and arbitrary $\PTF_d$ bits $h_j$, then for $\ell\ge1$,
\[
 W:=\sum_j|w_j|\ \ge\ \frac{2^{\ell-\sqrt\ell}}{30 B_{n^{2d}}}.
\]
\end{corollary}
\begin{proof}
The integer score is at least $\lceil\theta\rceil$ throughout the support
of $U_*$ and at most $\lceil\theta\rceil-1$ throughout the support of $P$.
Subtract the two mean scores and apply \corref{cor:all} term by term.
\end{proof}

This step requires opposite answers on the two supports. The signed
quadratic estimate against $P$ and $U$ alone does not give this separation
of mean scores. In particular the exponent $n/4$ in \eqref{eq:main}
is a statement about distinguishing planting from uniform sampling.

\section{Exact votes on a generalized inner product restriction}\label{sec:gip}

We turn to a different experiment. Take independent uniform strings
$x^{(1)},\ldots,x^{(d+1)}\in\F^t$, where $d,t\ge1$, and put
\[
 G(x)=\GIP_{d+1,t}(x)=\sum_{i=1}^t\prod_{j=1}^{d+1}x_i^{(j)}
 \quad\text{in }\F,\qquad S(x)=(-1)^{G(x)}.
\]
Only the strings are sampled. The following map fixes almost all the
entries of the resulting matrix.

\begin{lemma}[Determinant restriction]\label{lem:gipdet}
There is a matrix $\Psi(x)$ of size $dt+1$ with each entry constant or
a single input bit and $\det_{\F}\Psi(x)=G(x)$.
\end{lemma}
\begin{proof}
Let $A$ be a $d$-by-$d$ block matrix with diagonal blocks $I_t$,
superdiagonal blocks $A_{j,j+1}=\diag(x^{(j+1)})$ for $j<d$, and
all other blocks zero. Let $u$ and $v$ be block columns with only the
last block of $u$ and first block of $v$ potentially nonzero, equal to
$x^{(1)}$ and $x^{(d+1)}$ respectively. Set
\[
 \Psi(x)=\begin{pmatrix} A&u\\ v^\top&0\end{pmatrix}.
\]
The determinant of $A$ is one. Writing $A=I+N_0$ gives
$A^{-1}=I+N_0+\cdots+N_0^{d-1}$ since $N_0^d=0$ and the characteristic
is two. Its $(1,d)$ block is the product of the superdiagonal blocks,
with the empty product $I_t$ when $d=1$. The scalar Schur complement
is $v^\top A^{-1}u=G(x)$.
\end{proof}

\begin{lemma}[Generalized inner product discrepancy, {\citealp{BNS}}]\label{lem:gip}
Let $f$ be a product of $d+1$ complex factors of modulus at most one,
with the $j$th factor independent of the $j$th string in the sense that
it omits that argument. Then
\[
 |\E_x S(x)f(x)|\le
 \eta_{d,t}:=(1-2^{-d})^{t/2^d}\le\exp(-t/4^d).
\]
\end{lemma}
\begin{proof}
Apply the argument of \lemref{lem:box} with the last string unduplicated.
The product of the $2^d$ signs is a character of the last string with
coefficient vector
\[
 z_i=\prod_{j=1}^d (x_i^{(j),0}+x_i^{(j),1})\quad\text{in }\F.
\]
Its average is $\ind[z=0]$. The coordinates of $z$ are independent
and each is one with probability $2^{-d}$. Take the $2^d$th root of
$(1-2^{-d})^t$, then use $1-u\le e^{-u}$.
\end{proof}

We give the two vote conventions separately. Write $\sigma(h)=1-2h$
for a bit $h$. The first bound below counts every occurrence of a
signed voter, including repetitions. The second permits a free top
threshold and signed integer coefficients.

\begin{theorem}[Finite restriction bounds]\label{thm:gip}
Let $n\ge dt+1$.
\begin{enumerate}
\item Suppose $h_1,\ldots,h_W$ are real thresholds, each of at most $s$
monomials of degree at most $d$, and
\[
 \sigma(F_n(X))\sum_{j=1}^W\sigma(h_j(X))\ge1\qquad\text{for every }X .
\]
Then
\begin{equation}\label{eq:leanvote}
 1\le W(1+2B_s)\exp(-t/4^d).
\end{equation}
\item If $F_n=\ind[\sum_j w_j h_j\ge\theta]$ everywhere, with arbitrary
$\PTF_d$ bits $h_j$, integer $w_j$ and real $\theta$, let $W=\sum_j|w_j|$
and $s'=((d+1)t)^d$. Then
\begin{equation}\label{eq:integer}
 W\ \ge\ \frac{1}{4B_{s'}\eta_{d,t}}
 \ \ge\ \frac{\exp(t/4^d)}{4B_{s'}} .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Pad the matrix in \lemref{lem:gipdet} by an identity block of size
$n-dt-1$, calling the resulting restriction $\Psi_n$. Each restricted
monomial omits at least one string. Assigning it to such a string turns
each phase of an affine combination of the monomials into a cylinder
product. For $\mathcal L(f)=\E_x S(x)f(x)$, the bound of
\lemref{lem:gip} therefore holds on all these phases. By
\lemref{lem:transfer} the absolute correlation of a single restricted
sign is at most $(1+2B_s)\eta_{d,t}$, padding feature lists if needed.
Average the unit-margin inequality on $\Psi_n$ and sum this bound.
This proves \eqref{eq:leanvote}.

For the second assertion the restricted test has only $(d+1)t$ input
bits. Repeating positions in degree-$d$ monomials gives $s'$ features.
For $f=h_j\circ\Psi_n$, put $a_b=\E[f\mid G=b]$. The bias
$\lambda=\E S=(1-2^{-d})^t$ follows by independence across coordinates,
and both values of $G$ have positive probability. Thus
\[
 2\E Sf=a_0-a_1+\lambda(a_0+a_1),\qquad
 |a_1-a_0|\le 2B_{s'}\eta_{d,t}+2\lambda\le4B_{s'}\eta_{d,t}.
\]
Here we used the bit version of \lemref{lem:transfer} and
$\lambda\le\eta_{d,t}$. The two conditional mean scores differ by at
least one, by integrality. Sum the last inequality with weights $|w_j|$.
\end{proof}

Taking $t=\lfloor(n-1)/d\rfloor$ gives $(d+1)t\le2n$ and hence
$\ln(4B_{s'})=O(d\log n)$ for $1\le d\le n-1$. In \eqref{eq:integer},
$t/4^d$ grows linearly in $n$ for fixed $d$. For
$d=\lfloor c\log_2 n\rfloor$ with fixed $0<c<1/2$, it is
$\Omega_c(n^{1-2c}/\log n)$, which dominates the logarithmic cost
$O((\log n)^2)$. This proves the rates stated in \secref{sec:intro}.

The matrix restriction can certify a worst-case lower bound because
an exact circuit must be correct on its image. Even a perfect estimate
on this image alone says little about an expectation under $U$, which
assigns it probability at most $2^{(d+1)t-n^2}$.

\section{Ranks and norms of determinant restrictions}\label{sec:slices}

A restriction with two groups of variables gives a table indexed by
one group on each side. We use two different encodings. Over $\F$ we
take the determinant bit itself. For real norms and sign-rank we take
its sign $(-1)^{\det_{\F}X}$. A rank computation in one encoding
does not by itself give the other.

\subsection{Two binary ranks by Cauchy--Binet}

\begin{theorem}[Binary slice ranks]\label{thm:ranks}
For $a\ge1$, let $A,B$ range over all $a\times a$ binary matrices.
Index rows by $A$ and columns by $B$. Each of the following tables has
rank $\binom{2a}{a}$ over $\F$.
\[
 T_1(A,B)=\det\begin{pmatrix}I&A\\B&I\end{pmatrix}=\det(I+BA),
 \qquad
 T_2(A,B)=\det\begin{pmatrix}I&A\\I&B\end{pmatrix}=\det(A+B).
\]
In particular, if $T_2=c+\sum_{i=1}^W g_i(\alpha_i(A),B)$ in $\F$
and each $\alpha_i$ takes at most $R$ values, then
$WR+1\ge\binom{2a}{a}$.
\end{theorem}
\begin{proof}
Block elimination gives the two determinant identities. For an
$a\times 2a$ matrix $D$ let $p(D)$ list all its maximal minors indexed
by the $a$-subsets of $[2a]$. By Cauchy--Binet,
$\det(DE^\top)=p(D)\cdot p(E)$ for $D,E$ of this shape. Indeed, expand
the determinant multilinearly in its columns. Terms with repeated column
indices vanish, and grouping the permutations of a fixed subset gives
the other determinant. Thus
\[
 T_1=p([I\ B])\cdot p([I\ A^\top]),\qquad
 T_2=p([I\ A])\cdot p([B^\top\ I]).
\]
The columns of the evaluation table $A\mapsto p([I\ A])$ are linearly
independent. They are exactly the functions $\det A_{S,T}$ on pairs
of equally sized subsets, including the empty minor $1$. To see this,
expand along the selected identity columns. Each nonempty minor has a
squarefree monomial matching its rows bijectively to its columns. No
other minor has that monomial, since the variables identify the two
sets. Squarefree monomials are independent as functions on the Boolean
cube over $\F$, by evaluating successively on supports of increasing
size. This proves independence. Transposing the input permutes the
rows and moving the identity block permutes the columns. Both evaluation
matrices in each product therefore have full column rank. Multiplying by
a left inverse and a right inverse recovers an identity matrix of order
$\binom{2a}{a}$, proving equality.

Each summand with at most $R$ row states has rank at most $R$, and the
constant table has rank at most one. Subadditivity proves the last claim.
\end{proof}

For example, a bit computed by thresholding a sum of literals has at most
$L+1$ row states when at most $L$ occurrences involve $A$. Hence an exact
parity of such bits, with possible output complementation, satisfies the
last inequality with $R=L+1$. Identity padding lets one take
$a=\lfloor n/2\rfloor$.

\subsection{The real sign table}

For a real matrix $D$ write $C_j(D)$ for its $j$th compound, the matrix
of all $j$-row by $j$-column minors in fixed orders. The operator norm
uses unnormalized Euclidean lengths. Flatten the sign $S$ of generalized
inner product into a matrix $S_{d,t}$ with the first string indexing
rows and the remaining $d$ strings indexing columns.

\begin{proposition}[Compound norm]\label{prop:gipspec}
For $1\le j\le2^t$,
\[
 \|C_j(S_{d,t})\|_{\op}^2\le \big(2^t(2^d-1)^t\big)^j .
\]
\end{proposition}
\begin{proof}
Let $H_t(x,z)=(-1)^{x\cdot z}$ be the Walsh matrix and let $P$ have
one row per tuple of the last $d$ strings, with a single one at their
coordinatewise product $z$. Then $S_{d,t}=H_tP^\top$,
$H_t^\top H_t=2^t I$, and $P^\top P$ is diagonal. Its entry at $z$
counts $(2^d-1)^{t-|z|}$ tuples, with $|z|$ the Hamming weight.
Cauchy--Binet gives $C_j(DE)=C_j(D)C_j(E)$ for compatible matrices,
and transposition commutes with compounds. Applying these identities
to the two Gram matrices bounds the squared norms by $(2^t)^j$ and
$((2^d-1)^t)^j$. Multiply the bounds.
\end{proof}

For a sign matrix $S$ of size $p\times q'$ define $\sr(S)$ as the
minimum real rank of a matrix $D$ with $S_{ij}D_{ij}\ge1$ entrywise.
A strict realization can be rescaled to satisfy this on a finite set.
Write $\gamma_2(D)$ for the infimum of
$\max_i\|u_i\|_2\max_j\|v_j\|_2$ over real factorizations
$D_{ij}=\langle u_i,v_j\rangle$. Define margin complexity $\mc(S)$ by
minimizing $\gamma_2(D)$ over the same unit-margin realizations, and
$\gamma_2^\delta(S)$ by taking the infimum under the entrywise condition
$|D_{ij}-S_{ij}|\le\delta$.

\begin{proposition}[Spectral bounds]\label{prop:spectral}
For a nonempty sign matrix $S$, put $L=\sqrt{pq'}/\|S\|_{\op}$. Then
\[
 \sr(S)\ge L,\qquad \mc(S)\ge L,\qquad
 \gamma_2^\delta(S)\ge(1-\delta)L\quad(0\le\delta<1).
\]
For the Walsh matrix $\mc(H_t)=\gamma_2(H_t)=2^{t/2}$.
\end{proposition}

\begin{proof}
For any $D=UV^\top$ the Frobenius pairing satisfies
\[
 |\langle S,D\rangle_F|
 \le\|S\|_{\op}\|U\|_F\|V\|_F
 \le\|S\|_{\op}\sqrt{pq'}\max_i\|u_i\|_2\max_j\|v_j\|_2.
\]
The left side is at least $pq'$ for unit margin and at least
$(1-\delta)pq'$ for entrywise approximation. The Walsh matrix has
operator norm $2^{t/2}$ and factors as $H_t I$, proving the equalities.

For completeness, we give the diagonal scaling proof of the sign-rank
bound of \citet{Forster}. Let $D$ have unit margin and rank $r$.
Minimize
\[
 \Phi(z)=\frac1{q'}\sum_j\ln\left(\sum_i |D_{ij}|e^{z_i}\right)
              -\frac1p\sum_i z_i .
\]
Translation of all coordinates by the same number leaves $\Phi$ unchanged.
On $\sum_i z_i=0$, $\Phi(z)\ge\max_i z_i$ because $|D_{ij}|\ge1$.
Its sublevel set through zero on this hyperplane is therefore compact,
so a global minimizer exists. Set
\[
 E_{ij}=\frac{D_{ij}e^{z_i}}{\sum_h |D_{hj}|e^{z_h}}
\]
there. The absolute column sums are one, and stationarity gives absolute
row sums $q'/p$. Weighted Cauchy--Schwarz in each row gives
$\sum_i|(Ex)_i|^2\le(q'/p)\sum_{i,j}|E_{ij}|x_j^2=(q'/p)\|x\|_2^2$.
Diagonal scaling preserves signs and rank. Pairing $S$ with a singular
value decomposition of $E$ now gives
$q'=\langle S,E\rangle_F\le r\|S\|_{\op}\sqrt{q'/p}$, as required.
\end{proof}

The two propositions imply $\sr(S_{d,t}),\mc(S_{d,t})\ge
(1-2^{-d})^{-t/2}$. At $d=1$ the determinant restriction has size
$t+1$ and its sign is $H_t$. In particular, the sign of a real affine
combination of $s$ tables, each with at most $R$ distinct rows, can
realize this sign only if $sR+1\ge2^{t/2}$. Indeed the underlying score
has rank at most $sR+1$. Shifting its constant slightly to resolve
accepted ties preserves the signs and this rank bound.

\begin{corollary}[Majority of comparisons]\label{cor:comp}
For $x,y\in\F^t$, suppose $H_t(x,y)$ is a majority of $s$ signs
$g_i(x,y)$, with ties positive, where $g_i$ is positive precisely if
$u_i(x)\ge v_i(y)$ for arbitrary real-valued $u_i,v_i$. Then
\[
 s\ge\frac{2^{t/2}-1}{2(t+2)}.
\]
This applies to affine thresholds on the two strings.
\end{corollary}
\begin{proof}
For one comparison label any $z\in\R$ by the number of $x'$ with
$u_i(x')<z$. These labels lie in $[0,2^t]$ and comparing the labels of
$u_i(x),v_i(y)$ preserves the answer. Indeed, if $u_i(x)<v_i(y)$ then
$x$ itself witnesses a strict increase. Use $t+1$ bits per label.

The comparison sign is the sum of an equality indicator and $t+1$
terms for the first differing bit, read from the most significant end.
At position $j$ the term is zero unless prefixes of length $j-1$ agree
and the bits differ, in which case it is the sign of the row bit
($+1$ for one). This is an inner product of signed unit coordinate
vectors indexed by prefix and bit, using the complemented bit on the
column side. Equality has the same unit cost by matching the whole
label. Concatenating the vectors gives squared lengths at most $t+2$
on both sides. The score $1+2\sum_i g_i$ has unit margin for the
majority, and direct sums of these factorizations give cost at most
$1+2s(t+2)$. Apply \propref{prop:spectral}.
\end{proof}

\section{Scope and formal verification}\label{sec:lean}

The distributional estimates allow arbitrary real coefficients inside
each threshold. The weight lower bounds control the sum of absolute
integer weights at the top, counting a repeated vote each time.
A single coefficient of large magnitude can account for many such
occurrences. The bounds give no corresponding count of distinct gates
under an arbitrary real top threshold. Also, a degree-$d$ monomial omits
a block for a specific reason, its support size. A bottom majority
with unrestricted support need not omit any block. The results leave
unrestricted $\MAJ^3$ and the containment question
$\mathsf P\subseteq\mathsf{TC}^0$ unresolved.

\subsection{Theorem map}

The companion library \id{CycleAndKernelTC0} uses Lean~4.36.0 and Mathlib
v4.36.0. Table~\ref{tab:map} omits the common module prefix.

\begin{table}[!htbp]
\caption{Kernel-checked statements and arguments supplied in prose.}\label{tab:map}
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}P{0.13\linewidth}P{0.323\linewidth}Y@{}}
\toprule
Status & Module or location & Scope\\
\midrule
Lean & \id{HiddenKernelTrace} &
Rank-one identity, $\chi^2=1$, trace with the first error in \eqref{eq:trace}, Frobenius and rank bounds.\\
Lean & \id{KernelEnergy}, \id{QuadraticKernel} &
Convolution, incremental estimate, signed factorization and phase bounds
(\thmref{thm:factored}).\\
Lean & \id{ThresholdWeights}, \id{TopGateFourier}, \id{PhaseVoters},
\id{QuadraticThreshold} &
Integer realization, cyclic inversion, transfer, signed real
$\PTF_2$ bound and both $2b_H$ second moments (\thmref{thm:main}).\\
Lean & \id{GIPCorrelation}, \id{DeterminantGIP} &
Generalized inner product discrepancy, the size-$dt+1$ literal
determinant and the unit-margin vote \eqref{eq:leanvote} at that size.\\
Lean & \id{CompoundSlices}, \id{MinorRank}, \id{GIPSpectral} &
Cauchy--Binet, both binary ranks, parity bound and compound estimate
(\thmref{thm:ranks}, \propref{prop:gipspec}).\\
Lean & \id{SignRankAndMarginLB} &
Spectral sign-rank and margin bounds, $\gamma_2$ factorization estimates,
exact Walsh margin and \corref{cor:comp}.\\
\midrule
Prose & \secref{sec:trace}, Appendix~\ref{app:refinements} &
Total variation refinement, diagonal energy comparison and sharpness,
degree window and conditional Schur reduction.\\
Prose & \secref{sec:cyl} &
Distributional cylinder theorem, including the direct-sum lemma,
truncation, uniform covariance and opposite-support applications.\\
Prose & Sections~\ref{sec:gip}--\ref{sec:slices} &
Identity padding, free-threshold version \eqref{eq:integer}, asymptotic
rates and applications of the spectral inequalities to particular slices.\\
\bottomrule
\end{tabularx}
\end{table}

Across the library, \id{AxiomCheck.lean} covers all 377 \id{theorem}
declarations and 27 definitions. The 404 dependency reports use only
\id{propext}, \id{Classical.choice} and \id{Quot.sound}. No proof uses
\id{sorry}. These totals include results outside this paper.

The verified phase theorem \id{signed_quadratic_phase} takes a row
decomposition. The library supplies it via \id{polynomial_split} and
uses the mass in \eqref{eq:mass} for \id{signed_ptf2_bound}. On the
restriction, \id{determinant_ptf_size} assumes the pointwise margin
of \thmref{thm:gip}(1). Its input \id{gip_cylinder} bounds a correlation
on strings. We prove \thmref{thm:cyl} separately.

The sign-rank and margin results are in \id{spectral_lower_bounds}.
The entrywise deduction for $\gamma_2^\delta$ uses \id{spectral_pairing}.
For a different matrix, the sign of $\sum_{i=1}^m(-1)^{x_i+y_i}$ with
positive ties and $m=65536j^4$, $j\ge1$, \id{majority_separation}
checks $\mc\le2m+1$ and $\gamma_2^{1/4}\ge2^j/8$.

\medskip
\noindent\textbf{Materials and disclosure.}
AI tools assisted extensively with proof development, formalization,
checking and writing. The paper and Lean sources are prepared for release at\par
\noindent\footnotesize\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/BinaryMatrix_Nonsingularity_PTF}.\par\normalsize

\clearpage

\appendix
\section{Refinements for the planted law}\label{app:refinements}

\subsection{Why the diagonal estimate loses a square root}

\begin{proposition}[Sharpness of \eqref{eq:diag} after squaring]\label{prop:sharp}
For some absolute $c>0$ and every sufficiently large even $n$, there
exists a real test $|H|\le1$ with
\[
 \left| S_2(H)-\sum_{v\ne0}|M_H(v,v)|^2\right|
 \ge c\,2^{-n/4}.
\]
\end{proposition}
\begin{proof}
Use $a=b=n/2$ and the notation of \secref{sec:trace}. For independent
uniform signs $\xi_v$, set $h(L)=\operatorname{sgn}\sum_{v\ne0}\xi_v f_v(L)$,
taking the sign at zero to be one. For fixed $L$, this signed sum $Z$
has second moment $s_L^2=\sum_{v\ne0} f_v(L)^2$ and fourth moment at most
$3s_L^4$ by expansion. H\"older's inequality
$\E Z^2\le(\E |Z|)^{2/3}(\E |Z|^4)^{1/3}$ gives
$\E_\xi|Z|\ge s_L/\sqrt3$. When $L$ has full row rank, $A=2^a-1$
nonzero directions in its kernel each contribute $A$ to $s_L^2$.
This event has probability at least $1-2^{-a}$. Thus we can fix signs
such that
\[
 \E_{v\ne0}\xi_v\Delta_v(h)
 =\frac{\sqrt A}N\E_L\left|\sum_{v\ne0}\xi_v f_v(L)\right|
 \ge\frac{\sqrt A}N\frac{(1-2^{-a})A}{\sqrt3}
 =\Omega(2^{-n/4}).
\]
Let $g(X)=\xi_w$ when $\ker X=\{0,w\}$ with $w\ne0$, and $g=0$ otherwise.
Under $P_v$, the rows span $v^\perp$ with probability
$p_{n-1,n}=2p_n$, as seen by counting independent columns in coordinates
on $v^\perp$. Hence $\Delta_v(g)=2p_n\xi_v-\E_U g$.
The marginal calculation in \propref{prop:trace} gives
$|\Delta(h)|\le 2A/N$. Therefore
$\E_{v\ne0}\Delta_v(h)\Delta_v(g)=\Omega(2^{-n/4})$.
For $H_\pm=(h\pm g)/2$ the two diagonal energies coincide because
$M_h=0$. The difference $S_2(H_+)-S_2(H_-)$ equals the last cross
moment. At least one of the two tests gives the asserted error.
\end{proof}

\subsection{A degree window for the Walsh sum}

For $0<\alpha<1/2$ let $h_2(\alpha)=-\alpha\log_2\alpha
-(1-\alpha)\log_2(1-\alpha)$ and let $\mathcal B$ consist of masks with
between $\alpha^2n^2$ and $(1-\alpha)^2n^2$ ones, inclusive. For $|H|\le1$,
\begin{equation}\label{eq:window}
 |\Delta(H)|\le
 \left(\sum_{D\in\mathcal B}|\widehat H(D)|^2\right)^{1/2}
       +10\cdot2^{-(1-h_2(\alpha))n}.
\end{equation}
Indeed, let $T$ consist of nonzero vectors with weight outside
$[\alpha n,(1-\alpha)n]$. For $j\le\alpha n$ the factor
$\alpha^j(1-\alpha)^{n-j}$ is at least $2^{-nh_2(\alpha)}$.
The binomial theorem and symmetry, excluding zero, give
$|T|\le 2\cdot2^{nh_2(\alpha)}-1$. If $h_2(\alpha)>1-1/n$, the last
term of \eqref{eq:window} exceeds $5$ and suffices by itself. Otherwise
$2\cdot 2^{nh_2(\alpha)}\le 2^n$, so division by $N=2^n-1$ gives
$|T|/N\le2\cdot2^{-(1-h_2(\alpha))n}$.

In \eqref{eq:walsh}, pairs with neither index in $T$ give masks in
$\mathcal B$, because $|uv^\top|=|u||v|$. Cauchy--Schwarz on at most
$N^2$ distinct masks gives the first term after normalization. For
$v\in T$ sum over all $u\ne0$ first, at cost at most $2|T|$ since
$|\Delta_v(H)|\le2$. Transposition gives the same cost for $u\in T$.
The intersection, subtracted once by inclusion-exclusion, costs at
most $|T|$ by Parseval and Cauchy--Schwarz. Division by $N$ proves
\eqref{eq:window}.

\clearpage
\subsection{Restriction by a Schur complement}\label{sec:schur}

There is also a dimension reduction that leaves the surviving entries
as literals. Its conditioning event must control the rank of the entire
set of frozen rows. A preassigned square block of size $k$ is invertible
with probability only $p_k\le1/2$ even when many other columns are
available.

\begin{proposition}[Adaptive pivot columns]\label{prop:schur}
Let $1\le m<n$, $k=n-m$, and fix $m$ live rows. Write $R$ for the
remaining $k$ rows and draw it uniformly conditioned on the event
$E=\{\rank R=k\}$. Choose a deterministic basis of $k$ columns from $R$,
for instance the lexicographically first one, and put those columns
last. Write $R=[C\ B]$ in this order. Draw independent uniform
$Z\in\F^{m\times k}$ and define
\[
 H_{R,Z}(Y)=H\left(\begin{pmatrix}Y+ZB^{-1}C&Z\\ C&B\end{pmatrix}\right),
\]
restoring the original row and column order in the argument of $H$.
For the planted gap $\Delta^{(j)}$ in dimension $j$, put
$u=p_{k,n}$ and $p=p_{k,n-1}$. Then
\begin{equation}\label{eq:schurerr}
 \sup_{|H|\le1}
 \big|\Delta^{(n)}(H)-\E_{R,Z}\Delta^{(m)}(H_{R,Z})\big|
 =2(1-p)-2(1-p_m)(1-u)<4\cdot 2^{-m}.
\end{equation}
\end{proposition}

\begin{proof}
The probabilities of $E$ are $u$ under $U$ and $p$ under $P$, since
under each $P_v$ the frozen rows are uniform in a space of dimension
$n-1$. We have $0<p<u$, $1-u<2^{-m}$ and $1-p<2^{1-m}$ by the
product formulas. The density of the conditional draw of $R$ against
uniform is at most $1/u<2$. Under $P$ the number of compatible nonzero
vectors is constant on $E$, equal to $2^m-1$. Thus both conditional
laws of $R$ are uniform on $E$.

Given such $R$, under $P$ the planted vector is uniquely parametrized
by $(w,B^{-1}Cw)$ with $w$ uniform nonzero in $\F^m$. For the live
rows $[Y_{\rm orig}\ Z]$, the constraint becomes
$(Y_{\rm orig}+ZB^{-1}C)w=0$. The change to $Y=Y_{\rm orig}+ZB^{-1}C$
is a bijection for each $Z$. Conditional on $R,w$, the matrix $Z$
is uniform and independent of $Y$, whose law is $P_w$ in dimension $m$.
Under $U$ both matrices are independent uniform. The reduced gap is
therefore exactly the difference of the two conditional expectations
given $E$. Once $R,Z$ are chosen, each live bit is copied or complemented
according to the fixed mask $ZB^{-1}C$.

To evaluate the cost of conditioning, the error is $\E_U H\Phi$, where
\[
 \Phi=
 \begin{cases}
  \rho-1,& E^c,\\
  (u^{-1}-1)-(p^{-1}-1)\rho,&E.
 \end{cases}
\]
It has mean zero. On $E^c$ the full matrix is singular, so $\Phi>0$
by \eqref{eq:likelihood}. Its integral there is $u-p$. On the
nonsingular set, contained in $E$, the integral is
$p_n(u^{-1}-1)=p_m(1-u)$, since $p_n=u p_m$. On $E$ with a singular
matrix, $\rho>1$ and $p<u$ imply $\Phi<0$. Hence the supremum is
$\E_U|\Phi|=2(u-p+p_m(1-u))$, attained by the sign of $\Phi$.
This is \eqref{eq:schurerr}.
\end{proof}

The live columns depend on the frozen rows. To see the risk of fixing
the pivot columns in advance, take the test
$F_n\ind[B\text{ singular}]$ for a prescribed square block $B$. Its
conditional gap on invertibility of $B$ is zero. Its original gap has
modulus $p_n-p_kp_m$, by conditioning on $B$ and using its Schur
complement. This stays bounded away from zero as both $k$ and $m$ grow.

\clearpage
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}